\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{float}
\usepackage{needspace}
\usepackage{enumitem}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{standalone}
\usetikzlibrary{calc,arrows.meta}

\definecolor{crossedge}{HTML}{B8C0CC}
\definecolor{circulantedge}{HTML}{718096}
\definecolor{matchingedge}{HTML}{E05A47}

\definecolor{circulantedge}{HTML}{718096}
\definecolor{matchingedge}{HTML}{E05A47}

\hypersetup{colorlinks=false}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}

\newtheorem{observation}[theorem]{Observation}

\theoremstyle{plain}

\theoremstyle{definition}

\theoremstyle{plain}
\newcounter{outerproof}
\newtheorem{claim}{Claim}[outerproof]
\renewcommand{\theclaim}{\arabic{claim}}

\newif\ifinouterproof
\AddToHook{env/proof/begin}{%
  \ifinouterproof\else
    \inouterprooftrue
    \stepcounter{outerproof}%
  \fi
}

\title{Hamilton cycles in $k$-regular bipartite graphs\\ of order at most $6k$}
\author{
Xiaozheng Chen\footnote{School of Mathematics and Statistics, Zhengzhou University, Zhengzhou 450000, P.R. China. Email: cxz@zzu.edu.cn. Supported by the National Natural Science Foundation of China (No. 12301457).}
, Bo Ning\footnote{College of Computer Science, Nankai University, Tianjin 300350, P.R. China. Email: bo.ning@nankai.edu.cn. Partially supported by the National Natural Science Foundation of China (No. 12371350) and the Fundamental Research Funds for the Central Universities, Nankai University (No. 63243151).}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
H\"aggkvist conjectured in 1976 that every $2$-connected
$k$-regular bipartite graph on at most $6k$ vertices
has a Hamilton cycle.
Chetwynd and H\"aggkvist established the bound $4.2k$
for $k\ge300$.
The bound was subsequently improved to $5k-12$ by Ash,
to $5k-8$ by Min Aung and to $6k-38$ by Jackson and Li
in 1994.
In this paper, we prove H\"aggkvist's conjecture.
Consequently, for every $k\ge3$, the minimum order of a
connected non-Hamiltonian $k$-regular bipartite graph
is $6k+2$.
\end{abstract}



\section{Introduction}
Szekeres (see~\cite{Jackson}) asked for which values of $N$ does every $2$-connected
$k$-regular graph on $N$ vertices have a Hamilton cycle?
Consider the classical theorem of Dirac~\cite{Dirac},
which implies that for $k\ge2$ every $k$-regular graph
on at most $2k$ vertices has a Hamilton cycle,
even without a connectivity assumption.
Jackson~\cite{Jackson} proved that under this assumption
$N\le3k$ suffices.
This result is essentially best possible, as there exist
non-Hamiltonian $2$-connected $k$-regular graphs of order
$3k+4$ for arbitrarily large even $k$.

For bipartite graphs, a larger order bound is possible.
Indeed, the bipartite analogue of Dirac's theorem due to
Moon and Moser~\cite{MM} implies that $N<4k$
suffices.
How far can this bound be increased by imposing
$2$-connectivity?
In 1976, H\"aggkvist posed the following conjecture.

\begin{conjecture}[H\"aggkvist~\cite{Haggkvist}]
\label{conj:haggkvist}
Every $2$-connected $k$-regular bipartite graph of order
at most $6k$ has a Hamilton cycle.
\end{conjecture}

The conjectured bound is best possible for every $k\ge3$,
as illustrated by the following construction of Jackson
and Li~\cite{JL}.
Take three disjoint copies of $K_{k,k}$.
Delete one edge from each of the first two copies and a
matching of size $k-2$ from the third.
Add one vertex to each part and join each new vertex to
all vertices of degree $k-1$ in the opposite part.
The resulting graph is a $2$-connected $k$-regular bipartite
graph of order $6k+2$.
It has no Hamilton cycle since deleting the two new vertices
leaves three components.

H\"aggkvist's conjecture has attracted considerable attention.
Chetwynd and H\"aggkvist~\cite{CH} proved that
$N\le4.2k$ suffices for $k\ge300$.
The upper bound on $N$ was subsequently improved to
$5k-12$ by Ash~\cite{Ash}, to $5k-8$ by Aung~\cite{Aung}.
In 1994, Jackson and Li~\cite{JL} proved
Conjecture~\ref{conj:haggkvist} for graphs of order
at most $6k-38$, leaving an additive gap of $38$ to
the conjectured bound.
In this paper, we prove Conjecture~\ref{conj:haggkvist}.

\begin{theorem}\label{thm:hamiltonicity}
Let $k\ge2$ be an integer.
Every $2$-connected $k$-regular bipartite graph of order
at most $6k$ has a Hamilton cycle.
\end{theorem}

Together with the construction above,
Theorem~\ref{thm:hamiltonicity} shows that the minimum
order of a connected non-Hamiltonian $k$-regular bipartite
graph is exactly $6k+2$ for every $k\ge3$.

Our proof is based on comparing longest cycles.
In Section~\ref{sec:omitted-edge}, we use P\'osa's path
rotations~\cite{Posa} and a counting argument inspired by
Woodall's hopping lemma~\cite{Woodall} to find a longest
cycle $Q$ containing all but two adjacent vertices $x$ and $y$.
We call the vertices of a cycle with a neighbour outside
the cycle its \emph{attachments}.
In Section~\ref{sec:exchanges}, we obtain other longest
cycles by replacing two consecutive vertices of $Q$
with $x$ and $y$.
We show that each such \emph{exchange} introduces at most
two new attachments.
On the other hand, by counting chords of $Q$, we show
in Section~\ref{sec:proof} that the average number of
new attachments is at least two.
The resulting equalities allow us to complete the proof.

\medskip
\noindent\textbf{Notation.}
All graphs considered here are finite, simple and undirected.
For a graph $F$, we denote its vertex and edge sets by
$V(F)$ and $E(F)$, respectively.
For $v\in V(F)$, let $N_F(v)$ and $d_F(v)$ denote the
neighbourhood and degree of $v$ in $F$.
For $D\subseteq V(F)$, put
$N_F(D)=\bigcup_{v\in D}N_F(v)$ and
$N_F[D]=N_F(D)\cup D$.
We write $F[D]$ for the subgraph induced by $D$,
$F-D$ for $F[V(F)\setminus D]$ and $F-v$ for $F-\{v\}$.
The order of a path or cycle is its number of vertices,
and its length is its number of edges.

Throughout Sections~\ref{sec:omitted-edge}--\ref{sec:proof},
let $G$ be a connected $k$-regular bipartite graph with
bipartition $(X,Y)$, where $k\ge2$ and
$|X|=|Y|=n\le3k$.
We may interchange $X$ and $Y$ and omit the subscript
$G$ from neighbourhoods and degrees.
For a cycle $Q$ of $G$, write $G_Q=G-V(Q)$.
A chord of $Q$ is an edge of $G[V(Q)]$ not belonging to $Q$.

\section{A longest cycle through all but two adjacent vertices}\label{sec:omitted-edge}
We show that if $G$ has no Hamilton cycle, then it has a longest
cycle $Q$ for which $G_Q$ is a single edge. 
We first use P\'osa's rotations~\cite{Posa} to obtain a spanning
path. Let $Q$ be a longest cycle
obtainable by joining an end of a spanning path of $G$ to an
internal vertex of that path. 
We then establish a counting argument inspired by
Woodall's hopping lemma~\cite{Woodall} to show that the
subpath outside $Q$ consists of a single edge.

\subsection{Path rotations and a spanning path}\label{subsec:rotations}
For a path $P$ in $G$,
we write $\overleftarrow{P}$ for the reverse of a path $P$.
Suppose that $z_jz_s\in E(F)$ for some $0\le j\le s-2$.
The path
$P'=z_0z_1\cdots z_jz_sz_{s-1}\cdots z_{j+1}$
is said to be obtained from $P$ by a \emph{rotation}
with pivot $z_j$ and fixed end $z_0$.
We call $z_s$ and $z_{j+1}$ the \emph{moving ends}
of $P$ and $P'$, respectively.
For convenience, we regard $P$ itself as obtained
from $P$ by a trivial rotation at $z_{s-1}$.

\begin{lemma}\label{lem:rotation}
Let $G$ be a $k$-regular bipartite graph, and let $P$
be a path of even order in $G$ with an end $x$.
Let $T$ be the set of all other ends obtainable
from $P$ by a sequence of rotations fixing $x$.
If
 $N_G(T)\subseteq V(P)\setminus\{x\}$,
then
 $|T|\ge \lceil(3k-1)/2\rceil.$
\end{lemma}

\begin{proof}
Write $(X,Y)$ for the bipartition, with $x\in X$.
Then $T\subseteq Y$. For a reachable path $P_1$, let $R(P_1)$ be
the set of ends attainable from $P_1$ in one rotation. The $k$ neighbours
of its moving end give distinct successors, so
$|T\setminus R(P_1)|=t:=|T|-k$.

Each reversed suffix starts and ends in $T$. Thus the prefix
before the first vertex of $T$ stays fixed, and the open
intervals between successive vertices of $T$ persist up to
order and reversal. Consider a nonsingleton interval $W$. Its ends
are distinct vertices of $X$ with nonempty sets $S_1,S_2$ of neighbours
in $T$. Only the last vertex of $W$ can meet the moving end,
since rotating at any earlier neighbour would give an end inside $W$.
Hence $S_1\cap S_2=\varnothing$, and paths ending in $S_1$ and $S_2$ traverse
$W$ in opposite directions.

We claim that $|S_1|+|S_2|\le2t+2$. If no rotation joins the two classes,
each has size at most $t$ by reversibility. Otherwise choose such a
rotation with a longest unchanged prefix $C$. It must reverse $W$,
so the two paths have the form
$P_1=C\,x_2\,D\,W\,L\,x_1$ and
$P_2=C\,x_1\,\overleftarrow L\,\overleftarrow W\,\overleftarrow D\,x_2$,
where $x_1\in S_1$ and $x_2\in S_2$.
Here $D$ or $L$ may be empty. We have
$R(P_1)\cap R(P_2)\cap(S_1\cup S_2)\subseteq\{x_1,x_2\}$.
Indeed, an end in $S_1$ on $C$ cannot be reached from $P_1$ in one
rotation, as this would reverse $W$ without changing the end class.
The same holds for $S_2$ on $C$ from $P_2$. No vertex of $D$ in $S_1\cup S_2$
belongs to $R(P_1)$. For $S_1$ the same direction argument applies, and
for $S_2$ the rotation would fix a longer prefix, including $x_2$.
Apply the symmetric argument to $\overleftarrow L$ on $P_2$.
Since $W$ contains no vertex of $T$, this proves the inclusion.
Each of $P_1,P_2$ misses just $t$ ends in one rotation, proving the claim.

Only the last vertex of the fixed prefix can meet $T$,
since an earlier neighbour would allow a rotation into the prefix.
It sends at most $k-1$ edges there, being the fixed end or having a
predecessor outside $T$. There are $k|T|$ edges
incident with $T$ and $|T|-1$ intervals, so some
interval sends more than $k$ edges to $T$. It cannot be a
singleton. By the claim it sends at most $2t+2$ such edges.
Thus $2t+2>k$ and $|T|=k+t\ge\lceil(3k-1)/2\rceil$.
\end{proof}

We now apply Lemma~\ref{lem:rotation} to establish
the existence of a spanning path.

\begin{lemma}\label{lem:spanning-path}
Let $G$ be a connected $k$-regular bipartite graph
of order at most $6k$, where $k\ge 2$.
Then $G$ has a spanning path.
\end{lemma}

\begin{proof}
Since $G$ is regular and bipartite, it has a perfect matching.
Choose a longest path $P$ for which $G-V(P)$ has a perfect matching,
allowing the empty matching. A single edge of a perfect matching
is an admissible choice.

The graph $F=G[V(P)]$ has $w$ vertices in each part. Suppose $w<n$,
and fix a perfect matching of $G-V(P)$. No end of a spanning path of
$F$ has a neighbour outside $F$, since appending that neighbour and
its mate would contradict the choice of $P$. Thus every such end
has degree $k$ in $F$, and $w\ge k\ge 2$. Since $G$ is connected,
some vertex of $F$ has a neighbour outside $F$. Opening a Hamilton
cycle of $F$ at this vertex would give a forbidden end. In particular,
the ends of any spanning path of $F$ are nonadjacent.

In each part, consider the set of vertices that occur as ends of
spanning paths of $F$. Let $p\le q$ be the sizes of these sets.
Fixing any one end, Lemma~\ref{lem:rotation} gives at least $\lceil(3k-1)/2\rceil$
nonneighbours in the opposite set. Thus at most $q(p-\lceil(3k-1)/2\rceil)$ edges
join the two sets. A vertex outside $F$ in the part opposite the
larger set has all its $k$ neighbours outside that set. It follows that
$k\le\lceil(3k-1)/2\rceil\le p\le q\le n-k\le 2k$.

\Needspace{4\baselineskip}
At least one edge leaves $F$, so $|E(F)|<kw$. Counting edges at the
two sets of ends and correcting for edges counted twice gives
$kw>|E(F)|\ge k(p+q)-q(p-\lceil(3k-1)/2\rceil)
=2k\lceil(3k-1)/2\rceil+{(q-\lceil(3k-1)/2\rceil)(2k-q)}+{(q-p)(q-k)}\ge 2k\lceil(3k-1)/2\rceil$.
Consequently $n\ge w+1\ge 2\lceil(3k-1)/2\rceil+2>3k$, a contradiction.
\end{proof}

\subsection{From a spanning path to a longest cycle}\label{subsec:longest-cycle}

For the rest of the proof, suppose that $G$ is non-Hamiltonian.
As a connected $2$-regular graph is a cycle, we have $k\ge3$.
By Lemma~\ref{lem:spanning-path}, $G$ has a Hamilton path.

Let $d_G(u,v)$ denote the distance between $u$ and $v$ in a graph $G$.
For a nonempty set $S\subseteq V(G)$, set
$d_G(v,S)=\min_{u\in S}d_G(v,u)$. For a Hamilton path $P$ of $G$ with ends
$x,y$, set $\mu(P)=\tfrac12\min\{d_P(x,N_G(y)),d_P(y,N_G(x))\}$.
Both distances are even by bipartiteness and positive since $G$
is non-Hamiltonian. Let $\mu(G)=\min_P\mu(P)$, where the
minimum is over all Hamilton paths of $G$.

Choose a Hamilton path $P_0=z_1z_2\cdots z_{2n}$ with
$\mu(P_0)=\mu(G)$. By reversing $P_0$ and interchanging $X$ and $Y$
if necessary, we may assume that $z_1\in X$ and
$z_{2\mu+1}z_{2n}\in E(G)$. Then
$Q_0=z_{2\mu+1}z_{2\mu+2}\cdots z_{2n}z_{2\mu+1}$ is a cycle of
order $2(n-\mu)$ and $z_1z_2\cdots z_{2\mu}$ is a Hamilton path
of $G_{Q_0}$.

Let $Q$ to be any cycle of order $2(n-\mu(G))$ for which
$G_Q$ has a Hamilton path. A vertex of $Q$ is an \emph{attachment}
if it is adjacent to an end of some Hamilton path of $G_Q$.
Let $A(Q)$ be the set of attachments, $A_X(Q)=A(Q)\cap X$
and $A_Y(Q)=A(Q)\cap Y$. We omit the argument $Q$ when it is clear
from the context.

Choose a direction of traversal of $Q$. For each $v\in V(Q)$,
let $v^-$ and $v^+$ denote the predecessor and successor of $v$,
respectively. For $D\subseteq V(Q)$,
let $D^\pm=\{v^\pm:v\in D\}$. For an integer $r\ge0$, the vertices $v+r$ and
$v-r$ are reached from $v$ by taking $r$ steps in the forward and
backward directions, respectively. 
For distinct $p,q\in V(Q)$, let $[p,q]$ denote the path from
$p$ to $q$ along $Q$ in the chosen direction. The distance
$d_Q(p,q)$ is the smaller of the lengths of $[p,q]$ and $[q,p]$.
A \emph{segment} of $Q$ is a path $[p,q]$ whose ends
are attachments and whose internal vertices are not.

The following lemma establishes two distance bounds
between attachments.

\begin{lemma}\label{lem:attachment-spacing}
Let $G$ be a connected non-Hamiltonian $k$-regular bipartite
graph of order $2n$ with bipartition $(X,Y)$, where $n\le 3k$.
Let $\mu=\mu(G)$ and let $Q$ be any cycle of length $2(n-\mu)$
in $G$ such that $G_Q$ has a Hamilton path.
Then $\mu<k$. Moreover, the following assertions hold.

\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Let $x$ and $y$ be the ends of a Hamilton path
of $G_Q$. If $a\in A_X$ and $b\in A_Y$ satisfy
$ay,bx\in E(G)$, then $d_Q(a,b)\ge 2\mu+1$.

\item Any two distinct vertices of $A$ are at distance
at least three on $Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
By the minimality of $\mu$, the last vertex of any Hamilton
path of $G$ has no neighbour among the first $2\mu$ vertices.
Consequently, every Hamilton path of $G[V(Q)]$ starting
at a vertex of $A$ ends at a vertex with no neighbour in $G_Q$.
Indeed, we may prepend a Hamilton path of $G_Q$ ending at
a neighbour of the starting vertex.

To prove (i), let $T$ be a Hamilton path of $G_Q$ from
$y$ to $x$.
By bipartiteness, a shortest path from $a$ to $b$ on $Q$
has the form $aw_1\cdots w_{2d}b$.
Let $D$ be the other path on $Q$ from $b$ to $a$.
Then $w_1\cdots w_{2d}\,D\,T$ is a Hamilton path of $G$
ending at $x$, which is adjacent to its $(2d+1)$st
vertex $b$.
By the minimality of $\mu$, we have $d\ge\mu$,
and hence $d_Q(a,b)\ge2\mu+1$.

\begin{claim}\label{claim:mu-bound}
We have $\mu<k$.
\end{claim}

\begin{proof}
Suppose that $\mu\ge k$.
Recall that $P_0=z_1\cdots z_{2n}$ is a Hamilton path
of $G$ with $\mu(P_0)=\mu$ and
$Q_0=z_{2\mu+1}\cdots z_{2n}z_{2\mu+1}$.
Since $n\le3k$, we have $|V(Q_0)|=2(n-\mu)\le4\mu$.

We first observe that the other end of any Hamilton path
of $G_{Q_0}$ ending at $z_{2\mu}$ has no neighbour on $Q_0$.
Otherwise, applying (i) to $Q_0$ and using the edge
$z_{2\mu}z_{2\mu+1}$, we obtain
$|V(Q_0)|\ge4\mu+2$, a contradiction.

Consider all paths obtained from $P_0$ by a sequence of
rotations fixing $z_{2n}$.
By the preceding observation, every pivot lies in
$G_{Q_0}$, so the edge $z_{2\mu}z_{2\mu+1}$ is preserved.
Thus all neighbours of the moving ends lie in
$Y\cap V(G_{Q_0})$.
If we fix $z_1$ instead, the minimality of $\mu$ ensures
that the first $2\mu$ vertices remain unchanged.
Hence all neighbours of the moving ends lie in
$X\cap V(Q_0)$.

Let $B$ be either set of attainable moving ends.
Since $G$ is non-Hamiltonian, no vertex of $B$ is adjacent
to the corresponding fixed end.
By Lemma~\ref{lem:rotation}, we have
$|B|\ge\lceil(3k-1)/2\rceil$.
Moreover, $B$ is a proper subset of its part.
As $G$ is connected, some vertex of $N_G(B)$ has a
neighbour outside $B$.
Counting edges between $B$ and $N_G(B)$ gives
$k|B|<k|N_G(B)|$.
It follows that both $\mu$ and $n-\mu$ are at least
$\lceil(3k-1)/2\rceil+1$, contrary to $n\le3k<2(\lceil(3k-1)/2\rceil+1)$.
\end{proof}

Since each end of a Hamilton path of $G_Q$ has at most
$\mu$ neighbours in $G_Q$, Claim~\ref{claim:mu-bound}
gives $|A_X|,|A_Y|\ge\rho=k-\mu>0$.

It remains to prove (ii).
No two attachments are adjacent on $Q$, since deleting
the edge between them would contradict the opening
observation.
Orient $Q$ and suppose, by symmetry, that
$h^-,h^+\in A_Y$ for some $h\in X$.
Deleting $h^-h$ from $Q$ and applying the opening
observation gives $S:=N_G(h)\subseteq V(Q)$.

For each $s\in S$, delete either of the two edges of $Q$
incident with $s$ and consider all paths obtained by
rotations in $G[V(Q)]$ fixing $s$ and preserving every
edge of $Q$ incident with $h$ that remains after the
initial deletion.
Let $F\subseteq X\cap V(Q)$ be the set of all attainable
moving ends.
In particular, $S^-\cup S^+\subseteq F$ and $h\in F$.

\begin{claim}\label{claim:rotation-ends}
We have $N_G(F)\subseteq V(Q)$.
Moreover, for every nontrivial component $W$ of $Q-F$,
the vertices of $W$ occur consecutively on every resulting
path, and only the last vertex of $W$ on the path can be
adjacent to the moving end.
\end{claim}

\begin{proof}
Let $P$ be a resulting path with fixed end $s\in S$
and moving end $u\in F$.
If $s\in\{h^-,h^+\}$, then $s\in A_Y$, so the opening
observation gives $N_G(u)\subseteq V(Q)$.
Otherwise, both edges of $Q$ incident with $h$ remain on $P$.
Rotating $P$ at $h$ while fixing $u$ replaces $s$ by
$h^-$ or $h^+$.
Applying the opening observation again gives
$N_G(u)\subseteq V(Q)$.

Since $S^-\cup S^+\subseteq F$, every vertex of $S$
is isolated in $Q-F$.
Thus no edge of $W$ is removed by the initial deletion.
Nor can any subsequent rotation delete an edge of $W$,
since this would produce a moving end in $V(W)$,
contrary to the definition of $F$.

If $u$ were adjacent to a vertex of $W$ other than the
last one on $P$, a rotation at that vertex would produce
a moving end in $V(W)$.
This rotation is permitted since $h\in F$ and hence
$h\notin V(W)$, a contradiction.
\end{proof}

Fix a nontrivial component $W=[p,q]$ of $Q-F$.
All vertices of $S$ lie on $[q,p]$.
For each $s\in S$, select the neighbour of $s$ on $[q,p]$
in the direction of $h$.
Since only $h$ is selected twice, exactly $k-1$ vertices
of $F$ are selected.

\begin{claim}\label{claim:selected-vertices}
No selected vertex has a neighbour in $W$, and every
other vertex of $F$ has at most one neighbour in $W$.
Moreover,
$S^-\cap N_G(p)=S^+\cap N_G(q)=\varnothing$.
\end{claim}

\begin{proof}
By Claim~\ref{claim:rotation-ends}, every vertex of $F$
has at most one neighbour in $W$.
For each $s\in S$, the paths $[s,s^-]$ and
$\overleftarrow{[s^+,s]}$ traverse $W$ in opposite
directions.
Applying Claim~\ref{claim:rotation-ends} to these two
paths gives $s^-p,s^+q\notin E(G)$.

Suppose that $s$ precedes $h$ on $[q,p]$.
Then $s^+$ is selected.
Rotating $[h^+,h]$ at $s$ gives a path ending at $s^+$
and traversing $W$ from $p$ to $q$.
By Claim~\ref{claim:rotation-ends}, only $q$ can be
adjacent to $s^+$ in $W$.
Since $s^+q\notin E(G)$, the vertex $s^+$ has no
neighbour in $W$.
The case where $s$ follows $h$ on $[q,p]$ follows by
reversing the orientation of $Q$.
\end{proof}

Put $f=|F|$.
Since $F\subseteq X$, the graph $Q-F$ has exactly $f$
components.
Let $c$ be the number of its nontrivial components and
let $\tau$ be the number of edges joining $G_Q$ to its
$f-c$ isolated vertices.
Since $h^-$ and $h^+$ are isolated vertices of $Q-F$
and both are attachments, we have $\tau\ge2$.

\begin{claim}\label{claim:spacing-equality}
We have $\mu=1$, $f=2k$ and $c=k-1$.
Moreover, every nontrivial component of $Q-F$ has the
form $a^-aa^+$ for some $a\in A_X$ and receives exactly
one edge from each vertex of $F$ not selected for that
component.
\end{claim}

\begin{proof}
By Claim~\ref{claim:rotation-ends}, all neighbours of $F$
lie on $Q$.
By Claim~\ref{claim:selected-vertices}, each nontrivial
component of $Q-F$ receives at most $f-k+1$ edges from $F$.
Counting edges at $F$, we obtain
$kf\le k(f-c)-\tau+c(f-k+1)$.
Hence
\begin{equation}\label{eq:spacing-count}
 2\le\tau\le c(f-2k+1).
\end{equation}

In particular, $f\ge2k$.
On the other hand, Claim~\ref{claim:rotation-ends}
gives $F\cap A_X=\varnothing$.
Since $|A_X|\ge\rho$ and $n\le3k$, we have
$2k\le f\le n-\mu-|A_X|\le2k$.
Thus $f=2k$, $n=3k$, $|A_X|=\rho$ and
$F=(X\cap V(Q))\setminus A_X$.

It follows that every vertex of $Y$ in a nontrivial
component of $Q-F$ is adjacent on $Q$ to a vertex of $A_X$.
By the opening observation, none of these vertices has
a neighbour in $G_Q$.
Thus every edge from $X\cap V(G_Q)$ to $Q$ contributes
to $\tau$.
Since $|X\cap V(G_Q)|=\mu$ and each of these vertices
has at least $\rho$ neighbours on $Q$, we have
$\tau\ge\mu\rho$.

Every nontrivial component of $Q-F$ contains at least
one vertex of $A_X$.
Consequently, by~\eqref{eq:spacing-count},
$\mu\rho\le\tau\le c\le|A_X|=\rho$.
Since $\rho>0$, we have $\mu=1$ and equality holds
throughout.
In particular, $c=|A_X|=k-1$, so every nontrivial
component contains exactly one vertex of $A_X$ and
is therefore of the form $a^-aa^+$.

Equality also holds in the edge count at $F$.
Hence each nontrivial component receives exactly
$f-k+1=k+1$ edges from $F$, one from each vertex
not selected for that component.
\end{proof}

Let $[L,R]$ be the maximal subpath of $Q$ containing $h$
whose vertices in $Y$ all belong to $S$.
Both $L$ and $R$ lie in $F$, and neither is selected
for any nontrivial component of $Q-F$, since $L^+$
and $R^-$ select their neighbours towards $h$.

As $L\in S^-$ and $R\in S^+$,
Claims~\ref{claim:selected-vertices}
and~\ref{claim:spacing-equality} imply that $L$ is
adjacent to every vertex of $A_X^+$ and $R$ to every
vertex of $A_X^-$.
Since $|A_X|=k-1$, we obtain
$N_G(L)=A_X^+\cup\{L^+\}$ and
$N_G(R)=A_X^-\cup\{R^-\}$.

In particular, $R^+=a^-$ for some $a\in A_X$.
Consider the component $W=a^-aa^+$.
By Claim~\ref{claim:spacing-equality}, exactly $k+1$
edges join $F$ to $W$.
Since at most $k-1$ of these edges are incident with
$a^+$, the vertex $a^-$ has a neighbour
$d\in F\setminus\{R\}$.

By Claim~\ref{claim:selected-vertices}, no vertex of
$S^-$ is adjacent to $a^-$.
Thus $d$ precedes $L$ on $[a^+,a^-]$, since every
vertex of $X$ on $[L,R]$ other than $R$ belongs to $S^-$.
Moreover, $d^+\notin S$, as otherwise $d\in S^-$,
and $d^-\notin S$, as otherwise $d$ would be selected
for $W$.

By Claim~\ref{claim:spacing-equality}, there are
$f-c=k+1$ isolated vertices in $Q-F$, exactly $k$
of which belong to $S$.
Thus at least one of $d^-$ and $d^+$ belongs to a
nontrivial component of $Q-F$.
Since $d\in F$, it follows that either
$d^-\in A_X^+$ or $d^+\in A_X^-$.

If $d^-\in A_X^+$, then $Ld^-\in E(G)$.
Rotating $[L^+,L]$ at $d^-$ gives a path ending at $d$
and traversing $W$ from $a^-$ to $a^+$.
If $d^+\in A_X^-$, then $Rd^+\in E(G)$.
Rotating $\overleftarrow{[R,R^-]}$ at $d^+$ reverses
the subpath containing $W$ and again gives a path
ending at $d$ and traversing $W$ from $a^-$ to $a^+$.

Both rotations preserve the edges of $Q$ incident with $h$.
By Claim~\ref{claim:rotation-ends}, only $a^+$ can be
adjacent to $d$ in $W$, contrary to $da^-\in E(G)$.
This proves (ii).
\end{proof}

\begin{lemma}\label{lem:omitted-edge}
Let $G$ be a non-Hamilton $k$-regular bipartite graph
with $\mu(G)=\mu$.
Then there exists a cycle $Q$ of length $2n-2$ in $G$ such that
$G-V(Q)$ is an edge.
\end{lemma}

\begin{proof}
It suffices to show that $\mu=1$.
Suppose to the contrary that $\mu\ge 2$.
For the ends $x,y$ of a spanning path of $G_Q$, put
$t=|N_G(\{x,y\})\cap V(Q)|\ge 2(k-\mu)$.
These $t$ vertices divide $Q$ into $t$ paths.
By Lemma~\ref{lem:attachment-spacing}(ii) and parity,
each path with ends in the same part has length at least four.
By Lemma~\ref{lem:attachment-spacing}(i), each path with ends
in opposite parts has length at least $2\mu+1$.
There are at least two of the latter, so
\begin{equation}\label{eq:segment-count}
 2(n-\mu)\ge4t+2(2\mu-3),\qquad
 4(k-\mu)\le2t\le n-3\mu+3\le3(k-\mu)+3.
\end{equation}
If both ends had degree below $\mu$ in $G_Q$, then $2t\ge4(k-\mu)+4$.
Thus every spanning path of $G_Q$ has an end of degree $\mu$ and
closes to a cycle. If $v,w$ in opposite parts of $G_Q$ were nonadjacent,
open such a cycle at $v$. The other end has degree $\mu$, so rotating
at the predecessor of $w$ gives a spanning path with ends $v,w$,
both of degree below $\mu$. Hence $G_Q=K_{\mu,\mu}$.

Any two vertices in opposite parts of $G_Q$ can now be the ends of one
spanning path. Applying Lemma~\ref{lem:attachment-spacing}(i) to each segment with
ends in opposite parts gives~\eqref{eq:segment-count} for $t=|A|$.
If $(k-\mu)=1$, each part of $G_Q$ sends $\mu$ edges to $Q$, at most
$k-2=\mu-1$ to any one vertex. This gives $t\ge4$, a contradiction.
Thus~\eqref{eq:segment-count} yields $2\le(k-\mu)\le3$ and $|A_X|=|A_Y|=(k-\mu)$.
Every vertex of $G_Q$ meets all $(k-\mu)$ attachments in the opposite part.

Some segment with ends in opposite parts has length exactly $2\mu+1$.
Otherwise parity adds at least four edges to the first lower bound in
\eqref{eq:segment-count}, giving $4(k-\mu)\le3(k-\mu)+1$. Replace the interior of this
segment by a spanning path of $G_Q$. The discarded interior is a spanning path of the
new complementary subgraph, so the preceding conclusions apply again.
Both ends are attachments on both cycles. Each has $\mu$ neighbours
in each of two disjoint complementary subgraphs and one unchanged
cycle neighbour. Thus $k\ge2\mu+1$, forcing
$3\ge(k-\mu)\ge\mu+1\ge3$ and $((k-\mu),\mu,k)=(3,2,5)$.

Equality in~\eqref{eq:segment-count} forces two segments of length five and
four of length four on each cycle. The inserted five-edge path is
still one segment, since two would require at least six edges.
Only the two five-edge segments change parts, so the three attachments
in each part occur consecutively. Four steps from either end along
the unchanged arc we therefore find an attachment common to both
cycles. Its two unchanged cycle neighbours and two neighbours in each
complementary subgraph give degree at least six, contradicting $k=5$.
\end{proof}

\section{Exchanges on a longest cycle}\label{sec:exchanges}

By Lemma~\ref{lem:omitted-edge}, there is a longest cycle of order $2n-2$ whose complement is an edge. 
We exchange the two 
consecutive attachments on the cycle.
Our main goal is to show that each exchange
introduces at most two new attachments and to determine
their possible locations.

\subsection{Exchanges at short segments}\label{subsec:short-segments}

Let $Q$ be any cycle of order $2n-2$ for which $G_Q$ consists of
an edge $xy$, with $x\in X$ and $y\in Y$. The attachments in the
two parts are $A_X=N_G(y)\setminus\{x\}$ and
$A_Y=N_G(x)\setminus\{y\}$. Then, $|A_X|=|A_Y|=k-1\ge2$.
Let $U(Q)=V(Q)\setminus N_Q[A(Q)]$ be the set of vertices at
distance at least two from $A$ on $Q$. 
Recall a \emph{segment} of $Q$ is a path $[p,q]$ whose ends
are attachments and whose internal vertices are not.
We call a segment of length
three \emph{short} and denote the number of short segments by $s$.

\begin{lemma}\label{lem:short-segment}
Let $G$ be a non-Hamilton $k$-regular bipartite graph
with partition $(X,Y)$ and $Q$ be an arbitrary cycle of length $2n-2$.
Then $Q$ has a short segment. Moreover, the following assertions hold.

\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item Both $A^+$ and $A^-$ are
independent in $G$.

\item $|U(Q)\cap X|=|U(Q)\cap Y|=n-1-3(k-1)\le2$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:attachment-spacing}(ii), distinct attachments are at distance
at least three on $Q$. Hence the triples $\{a^-,a,a^+\}$,
$a\in A$, are pairwise disjoint. Since
$|A_X|=|A_Y|=k-1$, these triples cover exactly $3(k-1)$
vertices in each part. Thus
$|U\cap X|=|U\cap Y|=n-1-3(k-1)\le2$.

Each segment of length $d$ contains exactly $d-3$ vertices
of $U$. If no segment were short, every segment would contain
at least one vertex of $U$. Consequently,
$4\ge |U|\ge 2(k-1)\ge4$.
Equality holds throughout, so every segment has length four.
This forces all attachments to lie in the same part,
a contradiction.

Suppose that $A^+$ is not independent. By bipartiteness,
there exist $a\in A_X$ and $b\in A_Y$ such that
$a^+b^+\in E(G)$. Replacing $aa^+$ and $bb^+$ in $Q$
by $a^+b^+$ and the path $ayxb$ gives a Hamilton cycle
of $G$, a contradiction. Reversing the orientation of $Q$
proves the independence of $A^-$.
\end{proof}

Let $P_1,\ldots,P_s$ be the short segments of $Q$. For $1\le i\le s$,
write $P_i=a_i v_i u_i b_i$ with $a_i\in A_X$ and $b_i\in A_Y$.
Let $Q_i$ be the cycle obtained from $Q$ by replacing $a_i v_i u_i b_i$
with $a_i y x b_i$. We call this operation the \emph{exchange at
$P_i$}. Figure~\ref{fig:exchange} illustrates the exchange.

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,line width=.6pt,line cap=round,line join=round]
\foreach \shift/\cyclelabel/\topl/\topr/\botl/\botr in
  {0/Q/{v_i}/{u_i}/y/x,6.5/{Q_i}/y/x/{v_i}/{u_i}}{
 \begin{scope}[xshift=\shift cm]
 \draw (0,0)--(1.25,.67)--(2.95,.67)--(4.2,0);
 \draw[black!70] (0,0) .. controls (.65,-1.34) and (3.55,-1.34) ..
   (4.2,0);
 \draw[dashed,black!65] (0,0)--(1.25,-.16) (2.95,-.16)--(4.2,0);
 \draw[line width=1.3pt] (1.25,-.16)--(2.95,-.16);
 \node at (2.1,.23) {$\cyclelabel$};
 \fill (0,0) circle (1.6pt) node[left] {$a_i$};
 \fill (4.2,0) circle (1.6pt) node[right] {$b_i$};
 \fill (1.25,.67) circle (1.6pt) node[above] {$\topl$};
 \fill (2.95,.67) circle (1.6pt) node[above] {$\topr$};
 \fill (1.25,-.16) circle (1.6pt) node[below] {$\botl$};
 \fill (2.95,-.16) circle (1.6pt) node[below] {$\botr$};
 \end{scope}
}
\draw[{Stealth[length=6pt,width=4.6pt]}-{Stealth[length=6pt,width=4.6pt]}] (4.89,0)--(5.81,0);
\end{tikzpicture}
\caption{The exchange at $P_i$. }
\label{fig:exchange}
\end{figure}

Since $Q_i$ is a cycle of order $2n-2$ and
$G-V(Q_i)$ consists of the edge $u_iv_i$,
Lemma~\ref{lem:short-segment} also applies to $Q_i$.
Let
$A_i=A(Q_i)=N_G(\{u_i,v_i\})\cap V(Q_i)$.
Thus $A_i\setminus A$ is the set of new attachments on $Q_i$.
Since $a_i,b_i\in A\cap A_i$ and $x,y\notin A_i$,
the path $a_iyxb_i$ is a short segment of $Q_i$.
Hence the exchange is reversible, with $A\setminus A_i$
as the set of new attachments in the inverse exchange.

\begin{observation}\label{obs:exchange}
For every exchange at $P_i$, the following hold.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item For each $Z\in\{X,Y\}$,
$|(A_i\setminus A)\cap Z|=|(A\setminus A_i)\cap Z|.$
\item Every edge of $Q[U]$ belongs to $Q_i$.
\item Every vertex of $(A_i\setminus A)\setminus U$ has a unique
neighbour in $A\setminus A_i$ on $Q$.
\end{enumerate}
\end{observation}

\begin{proof}
(i) follows from $|A\cap Z|=|A_i\cap Z|=k-1$.
Since $V(P_i)\cap U=\varnothing$, (ii) follows.

For (iii), let $w\in (A_i\setminus A)\setminus U$.
By the definition of $U$ and the spacing of attachments
on $Q$, $w$ has a unique neighbour $a\in A$ on $Q$.
Since $aw$ remains on $Q_i$ and $w\in A_i$,
the spacing of attachments on $Q_i$ implies that
$a\notin A_i$.
\end{proof}

\subsection{New attachments}\label{subsec:new-attachments}

To bound the number of new attachments, we first determine
their possible locations. In the following lemma and its proof,
predecessors and successors are taken on $Q$ unless otherwise
specified.

\begin{lemma}\label{lem:exchange-location}
Let $G$ be a non-Hamiltonian $k$-regular bipartite graph
of order $2n$ with bipartition $(X,Y)$.
Let $Q$ be a cycle of length $2n-2$ in $G$ such that
$G-V(Q)$ consists of an edge $xy$, where $x\in X$ and $y\in Y$.
Put $A=A(Q)$, $A_X=A\cap X$, $A_Y=A\cap Y$ and
$U=V(Q)\setminus N_Q[A]$.

Let $Q_i$ be obtained from $Q$ by an exchange at the short
segment $P_i=a_i v_i u_i b_i$, where $a_i\in A_X$ and
$b_i\in A_Y$, and put $A_i=A(Q_i)$.
Traverse $Q$ and $Q_i$ from $a_i$ to $b_i$ along
$a_i v_i u_i b_i$ and $a_i y x b_i$, respectively.
Then
\begin{equation}\label{eq:attachment-location}
 A_i\setminus A\subseteq U\cup A_X^+
 \quad\text{or}\quad
 A_i\setminus A\subseteq U\cup A_Y^-.
\end{equation}
Moreover, the following hold.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If $A_i\cap A_Y^-\ne\varnothing$, then there exists
$c\in A_i\cap Y$ such that $c,c^+\in U$.

\item If $A_i\cap A_X^+\ne\varnothing$, then there exists
$r\in A_i\cap X$ such that $r^-,r\in U$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $v_i=a_i^+$ and $u_i=b_i^-$, Lemma~\ref{lem:short-segment}(i) gives
$(A_i\setminus A)\cap X\subseteq N_G(v_i)\setminus A^+$ and
$(A_i\setminus A)\cap Y\subseteq N_G(u_i)\setminus A^-$.
Hence $A_i\setminus(A\cup U)\subseteq A_X^+\cup A_Y^-$.

Suppose $p^+,q^-\in A_i\setminus A$ for $p\in A_X$ and $q\in A_Y$.
Then $p,q\in A\setminus A_i$.
If $p$ precedes $q$ on $[b_i,a_i]$, delete $pp^+$, $q^-q$
and $v_iu_i$ from $Q$. The chords $u_ip^+$ and $v_iq^-$
together with $pyxq$ join the three remaining paths into
a Hamilton cycle.

\Needspace{15\baselineskip}
Otherwise apply the same argument to the inverse exchange.
On $Q_i$, the attachments $q^-,p^+$ occur in this order on
$[b_i,a_i]$, and $(q^-)^+=q$ and $(p^+)^-=p$ are new
attachments on $Q$. This proves~\eqref{eq:attachment-location}.
Figure~\ref{fig:threepaths} illustrates the two cases.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=1.31cm,font=\small,line cap=round,line join=round,
 old/.style={line width=.58pt},cut/.style={dashed,black!65,line width=.55pt},
 new/.style={line width=1.02pt}]
\foreach \shift/\first/\second/\third/\fourth/\bl/\br/\tl/\tr/\caseword in
 {0/{p}/{p^+}/{q^-}/{q}/y/x/{u_i}/{v_i}/{$p$ precedes $q$},
  7.72/{q^-}/{q}/{p}/{p^+}/{v_i}/{u_i}/x/y/{$q$ precedes $p$}}{
 \begin{scope}[xshift=\shift cm]
 \coordinate (B) at (0,0);
 \coordinate (C) at (1.43,0);
 \coordinate (D) at (2.27,0);
 \coordinate (E) at (4.05,0);
 \coordinate (F) at (4.89,0);
 \coordinate (A) at (6.32,0);
 \coordinate (L) at (1.43,-.77);
 \coordinate (M) at (4.89,-.77);
 \coordinate (S) at (2.27,.77);
 \coordinate (T) at (4.05,.77);
 \draw[cut] (C)--(D) (E)--(F);
 \foreach \leftpt/\rightpt in {B/C,D/E,F/A}{
  \draw[old] (\leftpt)--node[midway,fill=white,inner sep=1pt] {$\cdots$} (\rightpt);
 }
 \draw[new] (D)--(S)--(B) (E)--(T)--(A) (C)--(L)--(M)--(F);
 \foreach \pt in {A,B,C,D,E,F,L,M,S,T}{\fill (\pt) circle (1.55pt);}
 \node[left] at (B) {$b_i$};
 \node[right] at (A) {$a_i$};
 \node[above,inner sep=1.6pt] at (C) {$\first$};
 \node[below,inner sep=1.6pt] at (D) {$\second$};
 \node[below,inner sep=1.6pt] at (E) {$\third$};
 \node[above,inner sep=1.6pt] at (F) {$\fourth$};
 \node[above] at (S) {$\tl$};
 \node[above] at (T) {$\tr$};
 \node[below] at (L) {$\bl$};
 \node[below] at (M) {$\br$};
 \node at (3.16,-1.18) {\caseword};
 \end{scope}
}
\end{tikzpicture}
\caption{The two orders on $[b_i,a_i]$ in Lemma~\ref{lem:exchange-location}.}
\label{fig:threepaths}
\end{figure}

Now let $t^-\in A_i\setminus A$ with $t\in A_Y$.
Then $t\in A_Y\setminus A_i$ and
$C:=(A_i\setminus A)\cap Y\subseteq U$ by~\eqref{eq:attachment-location}.
Suppose $c^+\notin U$ for every $c\in C$.
As $c\in U$, the definition of $U$ gives $c+2\in A_Y$.
The arc $[c,c+2]$ is unchanged, so neither $c^+$ nor $c+2$
belongs to $A_i$ by the spacing of attachments on $Q_i$.
Hence $c\mapsto c+2$ injects $C$ into $A_Y\setminus A_i$
but misses $t$ since $t^-\in A_i$, contradicting Observation~\ref{obs:exchange}(i).
Reversing $Q$ and interchanging $X$ and $Y$ gives the last
assertion.
\end{proof}

We next restrict the possible locations of new attachments.

\begin{lemma}\label{lem:short-segment-interiors}
Let $G$ be a non-Hamiltonian $k$-regular bipartite graph
of order $2n$ with bipartition $(X,Y)$, where $n\le 3k$.
Let $Q$ be a cycle of length $2n-2$ in $G$ for which
$G-V(Q)$ consists of an edge $xy$, with $x\in X$ and $y\in Y$.
For every exchange at a short segment $P_i$ of $Q$,
no vertex in $A_i\setminus A$ lies in the interior of any short
segment of $Q$.
\end{lemma}

\begin{proof}
Suppose that some vertex of $A_i\setminus A$ lies in
the interior of a short segment $P_j$ of $Q$.
Since $u_i,v_i\notin V(Q_i)$, we have $j\ne i$.
By symmetry, we may assume that $u_j\in A_i\setminus A$.
Thus $v_i u_j\in E(G)$.

Orient $Q$ and $Q_i$ as in Lemma~\ref{lem:exchange-location}.
Since $u_j\in A_i\cap X$, \eqref{eq:attachment-location}
rules out $u_j=b_j^+$.
Thus $P_j$ runs from $a_j$ to $b_j$, so $P_i$ and $P_j$
are disjoint.

No edge $wt$ of $Q[U]$ has $w\in A_i\cap Y$ and $t\in A_j\cap X$.
Otherwise, delete the interiors of $P_i$ and $P_j$ from $Q$
and join the remaining paths by $a_i y a_j$ and $b_i x b_j$.
Replacing $wt$ in the resulting cycle by $w u_i v_i u_j v_j t$
gives a Hamilton cycle.

Since $b_j^-=u_j\in A_i$ and $a_i^+=v_i\in A_j$,
Lemma~\ref{lem:exchange-location} gives edges $cc^+,r^-r$ of $Q[U]$
with $c\in A_i\cap Y$ and $r\in A_j\cap X$.
As $cr\notin E(Q)$, these edges are disjoint and hence
exhaust $U$ by Lemma~\ref{lem:short-segment}(ii).
Also $r^-\notin A_i$ and $c^+\notin A_j$.

Since $b_j^-\in A_i$, \eqref{eq:attachment-location} forces all new attachments
in $Y$ on $Q_i$ to lie in $U$. Hence $c$ is the only one.
As $b_j\notin A_i$, Observation~\ref{obs:exchange}(i) gives
$A_Y\setminus A_i=\{b_j\}$. Now $c^-\notin U$, so $c-2\in A_Y$.
As $c-2$ is two edges from $c$ on $Q_i$, it follows that $c-2=b_j$.
Similarly, $r+2=a_i$. Thus for every ordered pair of distinct
short segments with $v_i u_j\in E(G)$,
\begin{equation}\label{eq:uncovered-vertices}
 U(Q)=\{b_j+2,b_j+3,a_i-3,a_i-2\}\subseteq V([b_j,a_i]).
\end{equation}

On $Q_i$, the attachments $u_j$ and $c=b_j+2$ bound a short
segment. Since $b_jx\in E(G)$, applying~\eqref{eq:uncovered-vertices} to
$u_j b_j b_j^+ c$ and $a_i y x b_i$, in this order, gives
$U(Q_i)\subseteq V([b_i,u_j])$.
But $r^-\notin A_i$, and $r,r^+\notin A_i$ since $r=a_i-2$
and $a_i\in A_i$. Thus $r\in U(Q_i)\cap V([c,a_i])$, a contradiction
since $[c,a_i]$ and $[b_i,u_j]$ are disjoint.
\end{proof}

We now bound the number of attachments gained in an exchange.

\begin{lemma}\label{lem:exchange-bound}
Let $G$ be a non-Hamiltonian $k$-regular bipartite graph
of order $2n$ with bipartition $(X,Y)$, where $n\le 3k$.
Let $Q$ be any cycle of length $2n-2$ in $G$ for which
$G-V(Q)$ consists of the edge $xy$, with $x\in X$ and $y\in Y$.
For every exchange at a short segment $P_i$ of $Q$,
$|A_i\setminus A|\le 2$.
Moreover, the following hold.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item If $A_i\setminus A\ne\varnothing$, then $Q[U]$
contains an edge.
\item If $A_i\setminus A$ meets both $X$ and $Y$, then
$Q[U]$ contains two distinct edges, each with an end
in $A_i\setminus A$.
\end{enumerate}
\end{lemma}

\begin{proof}
Orient $Q$ and $Q_i$ as in Lemma~\ref{lem:exchange-location}.
We may assume that $A_i\setminus A\ne\varnothing$.

Suppose first that $A_i\setminus A\not\subseteq U$.
By~\eqref{eq:attachment-location}, Observation~\ref{obs:exchange}(iii)
and symmetry, we may assume that
$\varnothing\ne A_i\setminus(A\cup U)
\subseteq (A_Y\setminus A_i)^-$.
Choose $p\in A_Y$ with $p^-\in A_i$.

By Lemma~\ref{lem:short-segment-interiors} applied to the
exchange and its inverse, the segment ending at $p$ on $Q$
and the segment starting at $p^-$ on $Q_i$ both have length
at least four. Hence $p-2\in U$ and
$\{p-2,p+2\}\cap A_i=\varnothing$.
By Observation~\ref{obs:exchange}(i) and
Lemma~\ref{lem:short-segment}(ii),
$1\le |A_Y\setminus A_i|=|A_i\cap U\cap Y|
\le |U\cap Y|-1\le1$.
Thus $A_Y\setminus A_i=\{p\}$ and
$A_i\cap U\cap Y=\{c\}$ for some $c$.

Any vertex of $A$ at distance two from $c$ on $Q$
would belong to $A_Y\setminus A_i=\{p\}$, contrary to
$\{p-2,p+2\}\cap A_i=\varnothing$.
Hence $c^-,c^+\in U\setminus A_i$.
Since $|U\cap X|\le2$, we obtain
$A_i\setminus A=\{p^-,c\}$.
The two edges $c^-c$ and $cc^+$ of $Q[U]$ establish
both assertions.

Suppose now that $A_i\setminus A\subseteq U$.
We claim that for each $Z\in\{X,Y\}$ with
$A_i\cap U\cap Z\ne\varnothing$, some vertex of
$A_i\cap U\cap Z$ has positive degree in $Q[U]$.
Otherwise, all $s_Z=|A_i\cap U\cap Z|$ vertices would
be the midpoints of $s_Z$ distinct segments of length four
on $[b_i,a_i]$. These segments have at least $s_Z+1$
distinct ends, all in $(A\setminus A_i)\cap Z$ since
each is two edges from its midpoint on $Q_i$.
This contradicts Observation~\ref{obs:exchange}(i).

The claim immediately gives (i).
If all new attachments lie in one part, then
$|A_i\setminus A|\le2$ by Lemma~\ref{lem:short-segment}(ii).
Otherwise, the claim gives a new attachment in each part
with a neighbour in $Q[U]$.
Both neighbours lie outside $A_i$, since every edge of
$Q[U]$ belongs to $Q_i$ and no two attachments are
consecutive on $Q_i$.
Thus the two corresponding edges are distinct, proving (ii).
Moreover, the two neighbours belong to different parts,
so $|A_i\setminus A|\le |U|-2\le2$.
\end{proof}

\section{Proof of Theorem~\ref{thm:hamiltonicity}}\label{sec:proof}

\begin{proof}[Proof of Theorem~\ref{thm:hamiltonicity}]
Suppose that $G$ is non-Hamiltonian.
Then $k\ge3$, since every connected $2$-regular graph is a cycle.
By Lemma~\ref{lem:omitted-edge}, $\mu(G)=1$ and there exists a cycle $Q$
of length $2n-2$ for which $G_Q$ consists of a single edge.
Fix an arbitrary such cycle $Q$ and write $G_Q=xy$,
where $x\in X$ and $y\in Y$.
As in Section~\ref{sec:exchanges},
let $A=A_X\cup A_Y$ be the set of attachments of $Q$, where
$A_X=N_G(y)\setminus\{x\}$ and $A_Y=N_G(x)\setminus\{y\}$.

Let $P_1,\ldots,P_s$ be the short segments of $Q$.
For each $i$, write $P_i=a_i v_i u_i b_i$ with
$a_i\in A_X$ and $b_i\in A_Y$.
By bipartiteness, $v_i\in Y$ and $u_i\in X$.
Since $P_i$ is a segment between consecutive
attachments, neither $v_i$ nor $u_i$ belongs to $A$.

Let $Q_i$ be the cycle obtained from $Q$ by replacing
$P_i$ with $a_i y x b_i$, and put $A_i=A(Q_i)$.
Thus $G_{Q_i}$ consists of the edge $u_i v_i$.
By Lemma~\ref{lem:exchange-bound}, $|A_i\setminus A|\le2$
for every $i$.
We first show by counting chords that equality always holds.
For $Z\in\{X,Y\}$, put
$L_Z=\sum_{i=1}^s |(A_i\setminus A)\cap Z|$.

\begingroup
\renewcommand{\theclaim}{1}
\begin{claim}\label{claim:chord-equality}
We have $|A_i\setminus A|=2$ for every $i$,
$L_X=L_Y=s$ and $(k-3)(s-k+1)=0$.
\end{claim}
\endgroup
\begin{proof}
For each $i$, since $v_i\notin A$, all $k$ neighbours of $v_i$
lie on $Q$. Hence $v_i$ is incident with exactly $k-2$ chords of $Q$.
Since $G_{Q_i}$ consists of the edge $u_iv_i$,
we have $A_i\cap X=N_G(v_i)\setminus\{u_i\}$.
As $a_i$ and $u_i$ are the two neighbours of $v_i$ on $Q$,
the other ends of these chords form the set
$(A_i\cap X)\setminus\{a_i\}$.
Since $a_i\in A_X$, those outside $A_X$ are precisely
the vertices of $(A_i\setminus A)\cap X$.
Thus exactly $k-2-|(A_i\setminus A)\cap X|$ chords of $Q$
join $v_i$ to $A_X$.
Since distinct short segments have disjoint interiors, the vertices
$v_1,\ldots,v_s$ are distinct. Summing over all $i$, we obtain
$\sum_{i=1}^s(k-2-|(A_i\setminus A)\cap X|)=s(k-2)-L_X$
chords of $Q$ joining $\{v_1,\ldots,v_s\}$ to $A_X$.
Each vertex of $A_X$ is incident with two edges of $Q$ and one
edge to $y$, and hence with exactly $k-3$ chords of $Q$.
Since $|A_X|=k-1$, we have $s(k-2)-L_X\le (k-1)(k-3)$.
Counting the chords joining $\{u_1,\ldots,u_s\}$ to $A_Y$
in the same way gives $s(k-2)-L_Y\le (k-1)(k-3)$.
Thus, for each $Z\in\{X,Y\}$,
\begin{equation}\label{eq:chord-count}
 L_Z\ge s(k-2)-(k-1)(k-3)=s+(k-3)(s-k+1).
\end{equation}

We next show that $L_Z\ge s$ for each $Z\in\{X,Y\}$
by estimating $s$ from below.
Recall that $U=V(Q)\setminus N_Q[A]$.
By Lemma~\ref{lem:attachment-spacing}(ii), every segment
of $Q$ has length at least three.
Since $|A|=2(k-1)$, exactly $2(k-1)-s$ segments have
length at least four.
Each of these segments contains a nonempty sequence of
consecutive vertices of $U$ forming a component of $Q[U]$.
Thus $Q[U]$ has exactly $2(k-1)-s$ components.

By Lemma~\ref{lem:short-segment}, $s\ge1$ and $|U|\le4$.
Consequently, $2(k-1)-s\le4$, giving
$s\ge\max\{1,2k-6\}\ge k-2$.
Now~\eqref{eq:chord-count} yields
$L_Z\ge(k-2)^2-(k-1)(k-3)=1$.
In particular, $A_i\setminus A\ne\varnothing$ for some $i$.
By Lemma~\ref{lem:exchange-bound}(i), $Q[U]$ contains an edge.
Since $|U|\le 4$, $Q[U]$ has at most three components.
Hence $2(k-1)-s\le 3$, giving $s\ge 2k-5$.
 Therefore,
$(k-3)(s-k+1)\ge(k-3)(k-4)\ge0$.
By~\eqref{eq:chord-count}, we obtain $L_X,L_Y\ge s$.

By Lemma~\ref{lem:exchange-bound},
$2s\le L_X+L_Y=\sum_{i=1}^s|A_i\setminus A|\le2s$.
Hence $L_X=L_Y=s$ and $|A_i\setminus A|=2$ for every $i$.
Now~\eqref{eq:chord-count} gives
$0\ge(k-3)(s-k+1)\ge0$.
This proves the claim.
\end{proof}

A parity argument now allows us to strengthen the lower
bound on $s$ and determine $k$.

\begingroup
\renewcommand{\theclaim}{2}
\begin{claim}\label{claim:k=3}
    $s\ge2k-4$ and $k=3$.
\end{claim}
\endgroup
\begin{proof}
Suppose that $s=2k-5$.
Then $Q[U]$ has $2(k-1)-s=3$ components and at most
four vertices, so it contains at most one edge.
By Lemma~\ref{lem:exchange-bound}(ii), $A_i\setminus A$
is contained in one part for every $i$.
Since $|A_i\setminus A|=2$ by
Claim~\ref{claim:chord-equality},
we have $|(A_i\setminus A)\cap X|\in\{0,2\}$ for every $i$.
Thus $L_X$ is even, whereas $L_X=s=2k-5$ is odd,
a contradiction.
Hence $s\ge2k-4$, and Claim~\ref{claim:chord-equality}
gives $0=(k-3)(s-k+1)\ge(k-3)^2$.
Therefore $k=3$.
\end{proof}

By Claim~\ref{claim:k=3}, we have $k=3$ and $s\ge2$.
Thus $|V(Q)|=2n-2\le16$ and
$|A_X|=|A_Y|=|A_i\cap X|=|A_i\cap Y|=2$.
The four attachments divide $Q$ into four segments,
at least two of which are short.

By Claim~\ref{claim:chord-equality}, $|A_i\setminus A|=2$.
Since $a_i,b_i\in A\cap A_i$, we have
$A\cap A_i=\{a_i,b_i\}$.
Consequently, $A_i\setminus A$ contains exactly one vertex
from each part.
Since \(Q\) was chosen arbitrarily, these conclusions hold for every cycle of length \(2n-2\) whose complement is an edge.

\begingroup
\renewcommand{\theclaim}{3}
\begin{claim}\label{claim:two-short-segments}
Every cycle $Q$ of length $2n-2$ for which $G_Q$
consists of an edge has exactly two short segments.
\end{claim}
\endgroup

\begin{proof}
Suppose that $s\ge3$.
Since $Q$ has only four segments, three consecutive segments
must be short.
Orient $Q$ so that the first of these three segments
starts in $X$, and denote it by $P_i=a_iv_iu_ib_i$.
Let $b\in A_Y$ be the last vertex of the third segment.

Since $x,y\notin A_i$, we have
$A_i\setminus A\subseteq V(Q)\setminus A$.
By Lemma~\ref{lem:short-segment-interiors}, both vertices
of $A_i\setminus A$ lie in the interior of $[b,a_i]$.
Write $A_i\setminus A=\{c,d\}$, where $c$ precedes $d$
on $[b,a_i]$. In the following, we prove $[b,a_i]$ has length at least $8$.

Since $a_i,b\in A$, we have $v_i,b^+\in A^+$.
Then Lemma~\ref{lem:short-segment}(i)
gives $v_ib^+\notin E(G)$.
As $b^+\in X$ and $A_i\cap X\subseteq N_G(v_i)$,
we have $b^+\notin A_i$.
Thus $[b,c]$ has length at least two.
Since $[b,a_i]$ is unchanged by the exchange and
$c,d,a_i\in A_i$, Lemma~\ref{lem:attachment-spacing}(ii)
implies that both $[c,d]$ and $[d,a_i]$ have length
at least three.
Hence $[b,a_i]$ has length at least $2+3+3=8$.
Since $[a_i,b]$ has length nine, we obtain
$|V(Q)|\ge9+8=17$, a contradiction.
Therefore $s=2$.
\end{proof}

We now compare the positions of the short segments
before and after an exchange.

\begingroup
\renewcommand{\theclaim}{4}
\begin{claim}\label{claim:adjacent-short-segments}
There exists a cycle $Q$ of length $2n-2$ for which
$G_Q$ consists of an edge and the two short segments
of $Q$ are adjacent.
\end{claim}
\endgroup

\begin{proof}
Suppose otherwise.
Fix a short segment $P_i$ of $Q$ and orient $Q$ from
$a_i$ to $b_i$ along $P_i$.
The exchange at $P_i$ replaces $P_i$ with the short segment
$a_iyxb_i$ and leaves $[b_i,a_i]$ unchanged.
By Claim~\ref{claim:two-short-segments}, each of $Q$ and
$Q_i$ has exactly one short segment contained in $[b_i,a_i]$.
Denote these segments by $P_j$ on $Q$ and $P'$ on $Q_i$.

By assumption, $P'$ contains neither $a_i$ nor $b_i$.
Since $A\cap A_i=\{a_i,b_i\}$, both ends of $P'$ belong
to $A_i\setminus A$.
Hence neither end belongs to $V(P_j)$ by
Lemma~\ref{lem:short-segment-interiors}.
If $P_j$ and $P'$ intersected, then $P_j$ would lie
entirely in the interior of $P'$, forcing $P'$ to have
length at least five, a contradiction.
Thus $P_j$ and $P'$ are vertex-disjoint.

Since the two short segments are nonadjacent on both
$Q$ and $Q_i$, each of $P_j$ and $P'$ is at distance
at least four from either end of $[b_i,a_i]$ along this path.
As $P_j$ and $P'$ are vertex-disjoint, at least one edge
separates them.
Hence $[b_i,a_i]$ has length at least $4+3+1+3+4=15$,
giving $|V(Q)|\ge15+3=18$, a contradiction.
\end{proof}

By Claim~\ref{claim:adjacent-short-segments}, choose $Q$
with two adjacent short segments $P_i$ and $P_j$.
Orient $Q$ so that $P_j$ immediately follows $P_i$.
Interchanging $X$ and $Y$ if necessary, we may assume
that their common end $a$ belongs to $X$.
Thus $a_i=a_j=a$, and $P_i$ and $P_j$ together form
the directed path $b_i u_i v_i a v_j u_j b_j$ on $Q$.
Write $A_X=\{a,a'\}$ and $A_Y=\{b_i,b_j\}$.

Since the segments $[b_j,a']$ and $[a',b_i]$ are not short
and have odd lengths by bipartiteness, both have length
at least five.
The four segments of $Q$ occur in the following cyclic order.
\[
 b_i \xrightarrow[\overleftarrow{P_i}]{3} a
     \xrightarrow[P_j]{3} b_j
     \xrightarrow{\ge 5} a'
     \xrightarrow{\ge 5} b_i.
\]

Since $16\ge |V(Q)|\ge3+3+5+5=16$,
both $[b_j,a']$ and $[a',b_i]$ have length five.
Let $y_jx_j$ and $x_iy_i$ be the middle edges of
$[b_j,a']$ and $[a',b_i]$, respectively, where
$x_i,x_j\in X$ and $y_i,y_j\in Y$.
By the definition of $U$, $Q[U]$ consists of the two
independent edges $x_iy_i$ and $x_jy_j$.

For $h\in\{i,j\}$, $A_h\setminus A$ contains exactly
one vertex from each part.
By Lemma~\ref{lem:exchange-bound}(ii), both edges of $Q[U]$
have an end in $A_h\setminus A$.
Since these edges are disjoint and $|A_h\setminus A|=2$,
each has exactly one end in $A_h\setminus A$.

Since $b_h\in A_h$ and $d_{Q_h}(b_h,y_h)=2$,
Lemma~\ref{lem:attachment-spacing}(ii) gives $y_h\notin A_h$.
Thus $A_i\setminus A=\{x_i,y_j\}$ and
$A_j\setminus A=\{x_j,y_i\}$ (Figure~\ref{fig:last}).

\begin{figure}[H]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
  vertex/.style={circle,draw,fill=white,inner sep=0pt,minimum size=4.6pt},
  inserted/.style={rectangle,draw,fill=white,inner sep=0pt,minimum size=5.5pt}]
  \foreach \panel/\cyclelabel/\attachments/\leftu/\leftv/\rightv/\rightu in
    {0/Q/{0,3,8,13}/u_i/v_i/v_j/u_j,
     1/Q_i/{0,5,10,13}/x/y/v_j/u_j,
     2/Q_j/{0,3,6,11}/u_i/v_i/y/x}{
    \begin{scope}[xshift={\panel*5.25cm}]
      \draw[line width=.55pt] (0,0) circle (1.73cm);
      \node[font=\normalsize] at (0,0) {$\cyclelabel$};
      \foreach \t in {0,...,15}
        \coordinate (p\t) at ({90-22.5*\t}:1.73);
      \ifnum\panel=1
        \draw[line width=.95pt] (p1)--(p6);
        \foreach \t in {0,5}
          \draw[line width=.85pt,-{Stealth[length=4pt,width=4pt]}]
            ({90-22.5*\t}:1.73) arc[start angle={90-22.5*\t},
              end angle={71.5-22.5*\t},radius=1.73cm];
      \fi
      \foreach \t in {0,...,15}\node[vertex] at (p\t) {};
      \foreach \t in \attachments\node[vertex,fill=black] at (p\t) {};
      \ifnum\panel=1
        \foreach \t in {14,15}\node[inserted] at (p\t) {};
      \fi
      \ifnum\panel=2
        \foreach \t in {1,2}\node[inserted] at (p\t) {};
      \fi
      \foreach \t/\lab in {0/a,1/\rightv,2/\rightu,3/b_j,5/y_j,6/x_j,8/a',
                           10/x_i,11/y_i,13/b_i,14/\leftu,15/\leftv}
        \node at ({90-22.5*\t}:2.06) {$\lab$};
    \end{scope}
  }
\end{tikzpicture}
\caption{Exchanges at the two short segments meeting at $a$.
}
\label{fig:last}
\end{figure}

Orient $Q_i$ consistently with $Q$ on their common path
$[a,b_i]$.
Since $a,y_j\in A_i$, we have $v_j=a^+\in A_i^+$
and $x_j=y_j^+\in A_i^+$.
However, $x_j\in A_j\cap X\subseteq N_G(v_j)$,
contradicting the independence of $A_i^+$ by
Lemma~\ref{lem:short-segment}(i).
\end{proof}

\section*{Declaration on the Use of AI}

The authors used ChatGPT to assist in exploring proof
strategies, checking mathematical arguments, identifying
relevant references and improving the exposition of
the paper.
The authors have reviewed and verified the content
and take full responsibility for the final manuscript.

\end{document}